\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,microtype}
\usepackage[a4paper,textwidth=154mm,textheight=231mm,centering,headsep=15pt]{geometry}
\usepackage[unicode,hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Weakly integral braided fusion categories of cube-free dimension},
 pdfauthor={Tinhinane Amina Azzouz, Sebastian Burciu, Jingcheng Dong and Sébastien Palcoux},
 pdfkeywords={Braided fusion category, weak group-theoreticity, solvability,
 modular representation, Frobenius--Schur indicator, p-adic analysis, Teichmüller lifting}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\numberwithin{equation}{section}
\newcommand{\C}{\mathcal C}
\newcommand{\M}{\mathcal M}
\newcommand{\Zc}{\mathcal Z}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}
\newcommand{\CC}{\mathbb C}
\newcommand{\one}{\mathbf{1}}
\newcommand{\ve}{\mathbf e}
\newcommand{\dd}{\mathbf d}
\newcommand{\id}{\mathrm{id}}
\newcommand{\Vect}{\mathrm{Vec}}
\DeclareMathOperator{\FPdim}{FPdim}
\DeclareMathOperator{\Irr}{Irr}
\DeclareMathOperator{\Rep}{Rep}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\ord}{ord}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\nolinkurl{#1}}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\allowdisplaybreaks[1]

\begin{document}
\title[Braided fusion categories of cube-free dimension]{Weakly integral braided fusion categories\\of cube-free dimension}
\author[T.\,A. Azzouz]{Tinhinane Amina Azzouz}
\address{T.\,A. Azzouz, Beijing Institute of Mathematical Sciences and Applications,
Huairou District, Beijing, China}
\email{azzouzta@bimsa.cn}
\author[S. Burciu]{Sebastian Burciu}
\address{S. Burciu, Institute of Mathematics ``Simion Stoilow'' of the Romanian Academy,
P.O. Box 1-764, RO-014700 Bucharest, Romania}
\email{sebastian.burciu@imar.ro}
\author[J. Dong]{\\Jingcheng Dong}
\address{J. Dong, College of Mathematics and Statistics, and Center for
Applied Mathematics of Jiangsu Province, Nanjing University of Information
Science and Technology, Nanjing 210044, China}
\email{jcdong@nuist.edu.cn}
\author[S. Palcoux]{S\'ebastien Palcoux}
\dedicatory{GPT-6.3 Astra assisted with the research and preparation of this manuscript.\\
Complete human verification is pending.}
\address{S. Palcoux, Beijing Institute of Mathematical Sciences and Applications,
Huairou District, Beijing, China}
\email{sebastienpalcoux@gmail.com}
\urladdr{https://sites.google.com/view/sebastienpalcoux}
\begin{abstract}
Every complex braided fusion category of cube-free Frobenius--Perron
dimension is weakly group-theoretical. It is solvable if and only if its
M\"uger center is solvable. Thus every complex fusion category of
square-free dimension is solvable and, if integral, group-theoretical.
We exclude simple non-pointed integral modular categories of dimension
$n^2$ with $n$ square-free by comparing principal blocks at different
primes. A rank-one projection singles out an orbit of twist one in
each principal block. Using $p$-adic limits of tensor powers and
Teichm\"uller lifting, we prove block orthogonality for every complex
fusion category with commutative Grothendieck ring.
\end{abstract}
\maketitle

\section{Introduction}

Every finite group of square-free order is solvable. Does the
same hold for fusion categories of square-free dimension?
The Drinfeld center of a fusion category of dimension $n$ is a
nondegenerate braided category of dimension $n^2$. We prove that
all nondegenerate braided categories of dimension $n^2$ are
solvable for $n$ square-free. More generally, we determine the
obstruction to solvability in the braided case for cube-free dimensions.

Throughout the paper, fusion categories are over $\CC$ and dimension
means Frobenius--Perron dimension. A fusion category is \emph{weakly
integral} if its dimension is an integer, and \emph{integral} if
every simple object has integer dimension. An integer is
\emph{cube-free} if it divides $n^2$ for some square-free integer $n$.

\begin{theorem}\label{main}
Let $\C$ be a braided fusion category of cube-free dimension.
Then $\C$ is weakly group-theoretical. Moreover, $\C$ is solvable
if and only if its M\"uger center $\C'$ is solvable.
In particular, $\C$ is solvable if $4\nmid\FPdim(\C')$.
\end{theorem}

Here $\C'$ consists of the objects whose double braiding with
every object is trivial. The last assertion applies in particular
to nondegenerate categories ($\C'\simeq\Vect$) and slightly
degenerate categories ($\C'\simeq\mathrm{sVec}$).

A fusion category is \emph{weakly group-theoretical} if it is
categorically Morita equivalent to a nilpotent fusion category,
and \emph{group-theoretical} if it is Morita equivalent to a pointed
one. In a pointed category all simple objects are invertible.
A fusion category is \emph{solvable} if it can be obtained from $\Vect$
by successive extensions and equivariantizations by cyclic groups
of prime order \cite[Proposition~4.4]{ENO}.

Etingof, Nikshych and Ostrik asked whether every weakly integral
fusion category is weakly group-theoretical
\cite[\S11, Question~2]{ENO}. They proved solvability in dimension
$p^a q^b$ and group-theoreticity for integral categories of dimension
$pqr$, for distinct primes $p,q,r$
\cite[Theorems~1.6 and~9.2]{ENO}. In the braided case, Dong proved
weak group-theoreticity for dimensions $p^a q^b d$, with $d$
square-free and coprime to $pq$, and for $p^2q^2r^2$
\cite[Theorem~1.1]{D}. For braided categories of square-free
dimension, see Brugui\`eres and Natale \cite[\S6]{BN} in odd
dimension and Burciu and Dong \cite[Corollary~1.2]{BD} in general.

Burciu, Dong and Palcoux \cite[Theorem~15.3 and Corollary~15.4]{BDP}
proved weak group-theoreticity in the cube-free case with at most
five squared primes and Corollary~\ref{square} for at most five
primes. Their paper also treats modular blocks and denominators
\cite[\S3 and Theorem~6.9]{BDP}. Its two-orbit analysis and parity
argument \cite[Theorem~10.3 and Corollary~10.5]{BDP} concern primes
$p$ for which no twist order contains both $p$ and another prime.
Our proof removes both numerical bounds and uses no result of
\cite{BDP}.

The symmetric category $\Rep(A_5\times\Z/15\Z)$ has dimension
$30^2$ and is not solvable \cite[Proposition~4.5]{ENO}. Galindo,
Plavnik and Rowell constructed integral modular categories of dimension
$15^2$ that are not group-theoretical
\cite[Proposition~4.2 and Corollary~4.5]{GPR} ($p=3$, $q=5$).

\begin{corollary}\label{square}
Every fusion category of square-free dimension is solvable.
If it is integral, it is group-theoretical.
\end{corollary}
\begin{proof}
Let $\C$ have square-free dimension $n$. Its Drinfeld center
$\Zc(\C)$ is nondegenerate of dimension $n^2$
\cite[Corollary~3.9]{DGNO}, \cite[Proposition~8.12]{ENOa}.
Hence it is solvable by Theorem~\ref{main}. The forgetful functor
$\Zc(\C)\to\C$ is dominant by the induction formula
\cite[Proposition~5.4]{ENOa}, so $\C$ is solvable
\cite[Proposition~4.5]{ENO}. The integral case now follows from
\cite[Proposition~9.1]{ENO}.
\end{proof}

Integrality is necessary for group-theoreticity
\cite[Corollary~8.43]{ENOa}. A Tambara--Yamagami category on $\Z/3\Z$
has dimension six and a simple object of dimension $\sqrt3$ \cite{TY}.
More generally, a nonintegral category of square-free dimension $n$
has a faithful dimension grading by a nontrivial elementary abelian
$2$-group \cite[Theorem~3.10]{GN}. Its order divides $n$ by
\cite[Proposition~8.20]{ENOa}, so it is two. The neutral component
is integral of dimension $n/2$ and hence group-theoretical by
Corollary~\ref{square}.

Recall that a fusion category is \emph{simple} if its only fusion
subcategories are $\Vect$ and itself.

\begin{corollary}\label{consequences}
A simple fusion category of square-free dimension greater than one is
pointed of prime dimension. Every finite-dimensional semisimple Hopf
algebra over $\CC$ of square-free dimension is a split abelian extension
arising from an exact factorization of a finite group.
\end{corollary}
\begin{proof}
A nontrivial solvable category has a nontrivial invertible object
\cite[Proposition~4.5(iv)]{ENO}. In a simple category this object
generates the category, and its order must be prime.
If $H$ has square-free dimension, $\Rep(H)$ is integral of that
dimension, hence group-theoretical by Corollary~\ref{square}. Applying
\cite[Lemma~9.5]{ENO} with its usual fiber functor gives $H$ as a
bicrossed product associated to subgroups $K,L$ of a finite group $G$ with $G=KL$ and $K\cap L=1$,
with both cocycles trivial.
\end{proof}

\subsection*{Strategy of the proof}
Section~\ref{reduction} reduces the problem to a simple non-pointed
integral modular category. A key step is to detect the transparent
fermion of a slightly degenerate category with odd simple degrees
by a character of a minimal modular extension, even when the
extension has nonintegral simple degrees.

The resulting category has dimension $n^2$ with $n$ square-free.
For $p\mid n$, the characters congruent to the dimension character
at $p$ form the principal block $P_p$. In Section~\ref{local} we count
rotation eigenvalues to obtain a $p$-adic limit for tensor powers.
Teichm\"uller lifting separates the blocks. The local Weyl matrix
$W_p$ preserves $P_p$, and $pW_p$ has rank one there after reduction
at $p$.

Section~\ref{degrees} shows that $n$ is odd and the twist has order
$n$. In Section~\ref{selection} we compress $pW_p$ to the inertia-invariant
vectors of twist one. A quadratic identity turns the rank calculation
modulo $p$ into a rank-one
projection in characteristic zero. Its entries determine a unique
inertia orbit of maximal degree among the twist-one labels of $P_p$.

Variation on this orbit singles out a second orbit, of smaller
degree $d_p$ (Section~\ref{periods}). Using the maximal degree in
$P_p$, which can be smaller than $n/p$, allows us to treat twist
orders divisible by several primes. We draw an arrow $p\to q$
whenever $q\mid d_p$. In Section~\ref{graph} a parity argument shows
that an arrow forces a congruence at $p$ for the character chosen
at $q$. A weighted sum over the primes then contradicts the strict
bounds on character values.

\section{Reduction to a simple modular category}\label{reduction}

We equip weakly integral categories with their canonical positive
spherical structures \cite[Propositions~8.23 and~8.24]{ENOa}.
We write $d_X$ for the dimension, or \emph{degree}, of a simple
object $X$, and $0$ for the label of the unit. In a modular category
we use the unnormalized matrix $S$ with $S_{0X}=d_X$ and with the
convention of \cite[(1.6)]{NS}. Thus $S_{XY}$ is the trace of the
monodromy on $X\otimes Y^*$. The functions $\chi_X(Y)=S_{XY}/d_X$
are the distinct irreducible characters of the Grothendieck ring.

\subsection{The transparent fermion}
We first give a grading criterion. Its proof also recovers the
divisibility in \cite[Corollary~3.4]{Yu}.

\begin{lemma}\label{slight}
Let $\C$ be an integral slightly degenerate braided fusion category
of dimension $D$, with transparent fermion $f$. For each simple
$Y$ of $\C$ one has $2d_Y^2\mid D$. If all $d_Y$ are odd,
then $\C$ admits a finite cyclic grading in which $f$ has
nontrivial degree.
\end{lemma}
\begin{proof}
By \cite[Corollary~1.3]{JFR}, there is a pseudo-unitary minimal
modular extension $\mathcal B$ of $\C$. Thus
$\FPdim(\mathcal B)=2D$ and $\C$ is the centralizer of $f$ in
$\mathcal B$. Tensoring by $f$ pairs the simples of $\C$ without
fixed points, since $\theta_{fY}=-\theta_Y$.

For $W\in\Irr(\mathcal B)$ let $e_W=1+\delta_{W,fW}$. The monodromy
with $f$ gives a sign $\chi_Y(f)$, equal to $1$ precisely on $\C$.
Using $S_{fW,Y}=\chi_Y(f)S_{W,Y}$ and row orthogonality in
$\mathcal B$ gives
\begin{equation}\label{half}
 \sum_{Y\in\Irr(\C)} |S_{WY}|^2
 =\frac12\sum_{Y\in\Irr(\mathcal B)}
             (1+\chi_Y(f))|S_{WY}|^2=e_W D .
\end{equation}
If $W$ belongs to $\C$, then $e_W=1$ and $S_{W,fY}=S_{WY}$.
Summing $|\chi_W(Y)|^2$ over one representative of each pair gives
$D/(2d_W^2)$. This rational algebraic integer is an integer.

Now suppose all simple degrees in $\C$ are odd. The element
$z=\prod_{Y\in\Irr(\C)}[Y]$ of $K_0(\C)$ has odd dimension,
whereas any element fixed by multiplication by $[f]$ has even
dimension. Thus $([f]-1)z\ne0$. Since the characters of
$K_0(\mathcal B)$ separate its elements, some $W$ satisfies
\[
        \chi_W(f)=-1,\qquad
        \chi_W(Y)\ne0\quad\text{for all }Y\in\Irr(\C).
\]
Put $e=e_W$ and $h=d_W^2/e$. The object $W\otimes W^*$ belongs
to $\C$ by the monodromy grading. If $fW\simeq W$, its constituents
occur in $f$-pairs with equal multiplicities. Thus $h$ is a positive
integer in both cases.

For $Y\in\Irr(\C)$ set $\alpha_Y=S_{WY}/(\sqrt e\,d_Y)$.
Both $e\alpha_Y^2=\chi_Y(W)^2$ and
$d_Y^2\alpha_Y^2=h\chi_W(Y)^2$ are algebraic integers.
As $\gcd(e,d_Y^2)=1$, so is $\alpha_Y$. Equation~\eqref{half} gives
\[
               \sum_{Y\in\Irr(\C)} d_Y^2|\alpha_Y|^2=D.
\]
The simple degrees of $\mathcal B$ are square roots of integers
by \cite[Theorem~3.10]{GN}, so the balancing equation places the
entries of $S$ in a cyclotomic field. Average the identity over
a common cyclotomic field, where complex conjugation commutes with
the Galois group. The mean squared modulus of a nonzero algebraic integer is
at least one by the arithmetic-geometric mean inequality applied
to its norm. Since $\sum_Y d_Y^2=D$, every mean is one. At the unit
this gives $h=|\alpha_0|^2=1$.

It follows that $\sum_Y|\chi_W(Y)|^2=D$ on $\C$. Each
$|\chi_W(Y)|\le d_Y$ by the spectral radius of the fusion matrix,
so equality holds throughout. The phases $\chi_W(Y)/d_Y$ define a
grading, since equality in the triangle inequality forces every
constituent of a tensor product to have the product phase.
These phases form a finite subgroup of the circle and $f$ has
phase $-1$.
\end{proof}

\subsection{Removing the symmetric center}
The following elementary group argument will be used twice.

\begin{lemma}\label{group}
A finite group of cube-free order not divisible by four is solvable.
\end{lemma}
\begin{proof}
Let $p$ be the least prime divisor of the order of a nontrivial
such group $G$, and let $P$ be a Sylow $p$-subgroup. Then $P$ is
abelian of order $p$ or $p^2$, the latter possible only for odd $p$.
The group $N_G(P)/C_G(P)$ has order prime to $p$ and embeds in
$\operatorname{Aut}(P)$. For cyclic $P$ the prime-to-$p$ part of
$|\operatorname{Aut}(P)|$ divides $p-1$. For $P\simeq(\Z/p\Z)^2$
it is $(p-1)^2(p+1)$, whose prime factors are all smaller than the
odd prime $p$. Thus $N_G(P)=C_G(P)$.

Burnside's normal $p$-complement theorem gives a normal subgroup
of order $[G:P]$. Induction on $|G|$ proves the assertion.
\end{proof}

\begin{proposition}\label{minimal}
If Theorem~\ref{main} fails, there exists a simple non-pointed
integral modular category of cube-free dimension.
\end{proposition}
\begin{proof}
We use the closure properties of weak group-theoreticity and
solvability in \cite[Propositions~4.1 and~4.5]{ENO}.
First suppose that every braided category of cube-free dimension
with M\"uger center $\Vect$ or $\mathrm{sVec}$ is solvable.
For a general $\C$ of cube-free dimension, write
$\C'\simeq\Rep(H,u)$ by Deligne's theorem \cite[Theorem~2.1]{ENO}.
Here $u$ is central of order at most two and determines the parity.
Set $G=H/\langle u\rangle$. De-equivariantization by the central
subcategory $\Rep(G)$ gives a braided category $\C_G$ with
\[
 \FPdim(\C_G)=\FPdim(\C)/|G|,\qquad
 (\C_G)'=(\C')_G\simeq\Vect\ \text{or}\ \mathrm{sVec}
\]
by \cite[Propositions~4.26 and~4.30(iii)]{DGNO}. Its dimension is an
integer by divisibility \cite[Proposition~8.15]{ENOa}. Thus $\C_G$
is solvable, and its equivariantization $\C$ is weakly
group-theoretical. If $\C'$ is solvable, so are $\Rep(G)$ and $G$,
whence $\C$ is solvable. The converse follows by passage to a
fusion subcategory. If $4\nmid\FPdim(\C')=|H|$, then $G$ is
solvable by Lemma~\ref{group}, since $|H|$ divides $\FPdim(\C)$.

It remains to consider a nonsolvable $\C$ of least cube-free
dimension $D$ among those with $\C'\simeq\Vect$ or $\mathrm{sVec}$.
Suppose $\mathcal E=\Rep(G)\subset\C$ is a nontrivial Tannakian
subcategory. Then $\mathcal E\cap\C'=\Vect$, so the centralizer
$\mathcal E'$ in $\C$ has dimension $D/|G|$
\cite[Theorem~3.14]{DGNO}. Since $\mathcal E\subseteq\mathcal E'$,
we have $|G|^2\mid D$. Thus $|G|$ is square-free and $G$ is
solvable by Lemma~\ref{group}.

By \cite[Proposition~4.56(i),(iii),(iv)]{DGNO}, the support $H$
of the grading of $\C_G$ satisfies $\Rep(G/H)=\mathcal E\cap\C'=\Vect$.
Thus the grading is faithful. Its braided neutral component
$\mathcal B=(\mathcal E')_G$ has dimension $D/|G|^2$ and
$(\mathcal B')^G=\C'\vee\mathcal E$. The factors on the right
centralize each other and intersect trivially, so
$\FPdim(\mathcal B')=\FPdim(\C')$. In the dimension-two case
the image of the transparent fermion is still a fermion, since
the braided functor on $\mathcal E'$ preserves its self-braiding
$-\id$.
Thus $\mathcal B$ is solvable by minimality. Extension and
equivariantization by $G$ now give solvability of $\C$, a contradiction.

Consequently $\C$ contains no nontrivial Tannakian subcategory.
By Deligne's theorem every fusion subcategory has M\"uger center
$\Vect$ or $\mathrm{sVec}$. Any nontrivial faithful grading of $\C$
has abelian grading group by the braiding and a neutral component
of strictly smaller cube-free dimension
\cite[Proposition~8.20]{ENOa}. This would again imply solvability.
By the dimension grading \cite[Theorem~3.10]{GN},
$\C$ is integral. If $\C'$ were $\mathrm{sVec}$, then $2d_Y^2\mid D$
would force all $d_Y$ to be odd. Lemma~\ref{slight} would give a
nontrivial grading.

Thus $\C$ is nondegenerate. A nontrivial invertible object would
give a nontrivial grading by its monodromy scalars, since it cannot
be transparent. In particular $\C$ is non-pointed and none of its
fusion subcategories contains a fermion. Every fusion subcategory is
therefore nondegenerate. A proper nontrivial one would split off
as a tensor factor by \cite[Theorem~3.13]{DGNO}. Both factors
would be solvable by minimality. This proves simplicity.
\end{proof}

\section{Local modular actions and character congruences}\label{local}

Let $\M$ be a simple non-pointed integral
modular category of cube-free dimension $D$. We shall derive a
contradiction. We first determine the shape of $D$, then normalize the
projective modular action at each prime.

\subsection{The primes in the simple degrees}
Put $\Omega=\Irr(\M)$ and $\dd=(d_X)_{X\in\Omega}$. We use
$\ve_X$ for the coordinate vectors of $\CC^\Omega$. Let
$T=\operatorname{diag}(\theta_X)$, $N=\ord(T)$, and
$\zeta_m=\exp(2\pi i/m)$. The matrix $S$ is symmetric and
$S/\sqrt D$ is unitary, with square equal to duality.
The entries of $S$ belong to $\Q(\zeta_N)$ by the balancing
equation. For $a\in(\Z/N\Z)^\times$, write
$\sigma_a(\zeta_N)=\zeta_N^a$ and $\chi_{aX}=\sigma_a\chi_X$.
The formal codegrees
\[
           f_X=\sum_Y |\chi_X(Y)|^2=D/d_X^2
\]
are rational algebraic integers. In particular $d_X^2\mid D$.
As $f_{aX}=f_X$, Galois conjugation preserves degrees and
\begin{equation}\label{galois}
             \sigma_a(S_{XY})=S_{aX,Y}=S_{X,aY}.
\end{equation}
The unit is fixed because the dimension character is rational.

\begin{lemma}\label{strict}
If $X,Y$ are nonunits, then
$|S_{XY}|<d_Xd_Y$, also after any Galois conjugation.
In particular $S_{XY}=0$ if $\gcd(d_X,d_Y)=1$.
\end{lemma}
\begin{proof}
Every nonunit has degree greater than one, since a nontrivial
invertible would generate a nontrivial pointed subcategory. For fixed $X\ne0$,
$|\chi_X(Y)|\le d_Y$ by the spectral radius of the fusion matrix
of $Y$. The labels giving equality span a fusion subcategory.
Indeed, equality for two labels forces equality on every constituent
of their product by the triangle inequality, and duality preserves
equality. This subcategory is proper since
$\sum_Y|\chi_X(Y)|^2=D/d_X^2<D$. Thus only the unit gives
equality. The Galois assertion follows from \eqref{galois}.
If the degrees are coprime, $S_{XY}/(d_Xd_Y)$ is an algebraic
integer by B\'ezout's identity applied to $S_{XY}/d_X$ and
$S_{XY}/d_Y$. Its conjugates have modulus less than one, so it
vanishes. Compare \cite[Lemma~7.1]{ENO}.
\end{proof}

\begin{lemma}\label{squareform}
Every prime dividing $D$ divides some $d_X$. In particular
$D=n^2$ with $n$ square-free, and $d_X\mid n$ for all $X$.
\end{lemma}
\begin{proof}
Compare \cite[Corollary~10.10]{BP}. Write $\mathsf M(|z|^2)$ for the mean
squared modulus of the conjugates of a cyclotomic number $z$.
For a nonzero algebraic integer this mean is at least one.

For each $X\ne0$, some value $\chi_X(Y)$ vanishes. Indeed,
$S_{XY}/\operatorname{lcm}(d_X,d_Y)$ is an algebraic integer by
B\'ezout's identity. If the row had no zero, then
\[
 \frac{D}{d_X^2}
 =\sum_Y\mathsf M(|\chi_X(Y)|^2)
 \ \ge\ \sum_Y\left(\frac{d_Y}{\gcd(d_X,d_Y)}\right)^2
 \ >\ \sum_Y\frac{d_Y^2}{d_X^2}.
\]
The strict inequality already holds in the unit summand.
Consequently $\prod_Y[Y][Y^*]$ vanishes on all characters except
the dimension character. It equals $\prod_Y d_Y^2$ times the
primitive idempotent $D^{-1}\sum_Y d_Y[Y]$. Its unit coefficient
is an integer, so $D\mid\prod_Y d_Y^2$. Since $d_Y^2\mid D$ and
$D$ is cube-free, the assertions follow.
\end{proof}

\subsection{The local groups}
Set $s=S/n$. The Frobenius--Schur exponent of $\M$ is $N$
\cite[\S5]{NS}, and $N$ and $n$ have the same prime divisors by
\cite[Theorem~3.9]{BNRW}. The projective modular representation
factors through $\SL_2(\Z/N\Z)$ by \cite[Theorem~6.8]{NS}.
We use the matrices
\[
 w=\begin{pmatrix}0&-1\\1&0\end{pmatrix},\quad
 u=\begin{pmatrix}1&1\\0&1\end{pmatrix},\quad
 h_a=\begin{pmatrix}a&0\\0&a^{-1}\end{pmatrix}
\]
where $w,u$ act projectively by $s,T$, respectively.
For $p\mid n$ put $N_p=p^{v_p(N)}$. Let $U_p$ be the diagonal matrix
of $p$-primary parts $\theta_{X,p}$ of the twists. It is the power
of $T$ given by an exponent congruent to one modulo $N_p$ and zero
modulo $N/N_p$. Define a group of unitary matrices by
\[
                G_p=\langle U_p,sU_ps^{-1}\rangle .
\]
Its projective image is that of the $p$-factor of
$\SL_2(\Z/N\Z)$, since elementary upper and lower unipotents
generate $\SL_2$ over $\Z/N_p\Z$. Different $G_p$ commute even
before passing to the projective image. Indeed, a generator at $p$
and one at $q\ne p$ have scalar commutator, whose order must divide
both $N_p$ and $N_q$.

Fix $p$ and write $U=U_p$. Call a label $X$ \emph{active at $p$}
if $\theta_{X,p}\ne1$ and \emph{neutral at $p$} otherwise.
A vector is fixed by $G_p$ exactly when both it and its image under
$s$ are supported on neutral labels, since $s^2$ commutes with $U$.
The action on labels of $(\Z/N_p\Z)^\times$, embedded by taking
one in the other factors, will be called \emph{inertia at $p$}.

\subsection{A \texorpdfstring{$p$}{p}-adic proof of block orthogonality}
In this subsection let $\C$ be any complex fusion category
with commutative Grothendieck ring
$R=K_0(\C)$. Write $F\colon\Zc(\C)\to\C$ for the forgetful functor
and $\tau$ for the coefficient of the unit in $R$.

Fix a prime $p$ and a $p$-adic valuation $v_p$ with $v_p(p)=1$.
Over a finite splitting field $K/\Q_p$ the characters identify
$K\otimes R$ with a product of copies of $K$. Their values on $R$
are algebraic integers. Two characters lie in the same \emph{$p$-block}
if their reductions agree on $R$.

For a simple $Z\in\Zc(\C)$ let $\beta_Z^{-1}$ be the scalar by
which the double braiding acts on the unit in $Z\otimes Z^*$.
It is a root of unity, as the proof below shows. If $\C$ is
spherical, balancing gives $\beta_Z=\theta_Z^2$.

\begin{theorem}\label{power}
Suppose $p\mid\ord(\beta_Z)$, or just $p\mid\ord(\theta_Z)$ if
$\C$ is spherical. For every $p$-block $B$ of $R$ we have
\begin{equation}\label{blocksum}
          \sum_{\chi\in B}\frac{\chi(FZ)}{f_\chi}=0,\qquad
          f_\chi=\sum_{V\in\Irr(\C)}|\chi(V)|^2 .
\end{equation}
\end{theorem}
\begin{proof}
We first show that for every object $V$ of $\C$,
\begin{equation}\label{powerbound}
             \tau([V]^{p^k}[FZ])\longrightarrow 0
                       \quad\text{in }\Z_p .
\end{equation}
We then use Teichm\"uller lifts to isolate a single block.

\smallskip
\noindent\emph{A $p$-adic limit from rotation eigenvalues.}
Suppose first that $\C$ is spherical. Let $M$ be the twist order of
$\Zc(\C)$, $r=v_p(M)$ and $c=v_p(\ord(\theta_Z))>0$.
The integer on the left of \eqref{powerbound} is the dimension of
$\operatorname{Hom}_{\C}(F(Z^*),V^{\otimes p^k})$.
On this space the rotation of \cite[Lemmas~2.5, 2.7 and
Proposition~5.7]{NS} has $p^k$th power $\theta_Z^{-1}\id$,
and all its power traces lie in $\Q(\zeta_M)$.
By Newton's identities, eigenvalue multiplicities are constant
on Galois orbits over this field.

Each eigenvalue has $p$-part of order $p^{k+c}$ and prime-to-$p$
part of order dividing $M$. Since $r\ge c>0$, each orbit has
size $p^{\max(0,k+c-r)}$. Thus the valuation of the dimension
is at least $k+c-r$, proving \eqref{powerbound}.

\smallskip
\noindent\emph{Removing the sphericality assumption.}
Use the sphericalization $\widetilde\C$ of
\cite[Remark~3.1 and Proposition~5.14]{ENOa}. Its objects are pairs
$(V,b)$ with $b\colon V\to V^{**}$ and $b^{**}b=\delta_V$ for
the canonical tensor isomorphism $\delta\colon\id\to(-)^{****}$.

To lift $Z$, rescale its Drinfeld isomorphism $j\colon Z\to Z^{**}$
so that $j^{**}j=\delta_{FZ}$. This is possible by Schur's lemma,
since $\delta_{FZ}$ respects the half-braiding by naturality and
monoidality. The pairs $(FZ,\pm j)$ inherit the half-braiding
$c_{Z,V}$, since $c_{Z,V}^{**}(j\otimes b)=(b\otimes j)c_{Z,V}$
for $(V,b)\in\widetilde\C$. The central objects $Z_\pm$
are simple since every object of $\C$ lifts. Their twists square
to $\beta_Z$ by balancing.

Lift $V$ to $\widetilde V$ and use tildes for the corresponding
maps. Forgetting adds the multiplicities of the two lifts of the
unit. Tensoring by $(\one,-\id)$ interchanges these lifts and
also interchanges $\widetilde FZ_+$ and $\widetilde FZ_-$. Thus
\[
 \tau([V]^{p^k}[FZ])
    =\sum_{\pm}\widetilde\tau
       ([\widetilde V]^{p^k}[\widetilde FZ_\pm]).
\]
If $p\mid\ord(\beta_Z)$, both terms tend to zero by the rotation
count, with no division by two.

\smallskip
\noindent\emph{Separating the blocks by Teichm\"uller lifts.}
Let $\varphi\colon R\to\F_q$ be the common reduction of the
characters in $B$, with $\F_q$ its image, $q=p^h$. Choose a
generator $u$ of $\F_q^\times$. By the Chinese remainder theorem
we can choose an object $V$ with $\varphi([V])=u$ whose class
vanishes under every reduction with a different kernel. Indeed,
the kernels are maximal ideals containing $pR$, so each coefficient
in the simple basis can be chosen between $0$ and $p-1$.

It remains to distinguish the reductions with kernel $\ker\varphi$.
These are Frobenius conjugates of $\varphi$. Let $\omega$ be the
Teichm\"uller lift of $u$, the unique $(q-1)$st root of unity
reducing to $u$. Then $\chi(V)$ either has positive valuation or
equals $\omega^{p^j}t$ with $0\le j<h$ and $t$ a principal unit,
that is, $v_p(t-1)>0$. For $t\ne1$ the binomial theorem gives
$v_p(t^p-1)>v_p(t-1)$. Since $v_p$ is discrete on $K$, $t^{q^k}\to1$.

As $\omega^q=\omega$, the powers $[V]^{q^k}$ converge $p$-adically
in each character coordinate, hence in the simple basis. Their limit
$z\in\Z_p\otimes R$ has character values zero or $\omega^{p^j}$.
Since $u$ generates $\F_q^\times$, $\chi(z)=\omega$ precisely on $B$.

Write $e_\chi$ for the primitive idempotent of $\chi$.
Summing a geometric progression in each coordinate gives
\[
     e_B:=\sum_{\chi\in B}e_\chi
           =\frac{1}{q-1}\sum_{a=1}^{q-1}\omega^{-a}z^a .
\]
Thus $e_B$ is integral at $p$. Applying \eqref{powerbound} to
$V^{\otimes a}$ with exponents $q^k=p^{hk}$ gives $\tau(z^a[FZ])=0$
for every $a\ge1$. Hence $\tau(e_B[FZ])=0$. By character
orthogonality, $f_\chi e_\chi=\sum_X\chi(X^*)[X]$, so
$\tau(e_\chi[FZ])=\chi(FZ)/f_\chi$. This proves \eqref{blocksum}.
\end{proof}

\subsection{Character blocks in the modular case}
Return to $\M$ and identify its labels with their characters.
The \emph{principal block} $P_p$ contains $0$. By \eqref{galois},
conjugating the values amounts to permuting the arguments. Hence
the partition is independent of the place and $P_p$ is Galois-stable.
In particular, for $X\in P_p$,
\begin{equation}\label{principal}
 \chi_X(Y)\equiv d_Y \quad\text{at every place above }p
 \quad (Y\in\Omega).
\end{equation}

\begin{lemma}\label{blocks}
Each $p$-block spans a coordinate subspace invariant under $G_p$.
For every $Y$ active at $p$,
\begin{equation}\label{hit}
                 \sum_{Z\in P_p}d_Z\chi_Y(Z)=0 .
\end{equation}
If $p\mid d_X$, the block of $X$ is a singleton, $G_p$ fixes
$\ve_X$, and $S_{XY}=0$ for every $Y$ active at $p$.
\end{lemma}
\begin{proof}
In $\Zc(\M)\simeq\M\boxtimes\M^{\rm rev}$ the object
$(i,j^*)$ has twist $\theta_i/\theta_j$ and underlying object
$i\otimes j^*$. Since $s_{iX}=\chi_X(i)/\sqrt{f_X}$,
\eqref{blocksum} gives, for the coordinate projection $P_B$ onto a block $B$,
\[
 (sP_Bs^{-1})_{ij}=\sum_{X\in B}
 \frac{\chi_X(i)\overline{\chi_X(j)}}{f_X}=0
                       \quad(\theta_{i,p}\ne\theta_{j,p}).
\]
Thus $sP_Bs^{-1}$ commutes with $U$. As $s^2$ commutes with $U$,
$P_B$ commutes with both generators of $G_p$. Taking $B=P_p$
and $(i,j)=(Y,0)$ gives \eqref{hit} by symmetry of $S$.

If $p\mid d_X$, then $p\nmid f_X$ by square-freeness. Thus $e_X=e_{\chi_X}$
is integral at $p$ and separates $X$ from all other labels after
reduction. The block is a singleton, so the displayed vanishing
with $j=0$ gives $S_{iX}=0$ for all active $i$. Hence $s\ve_X$
is neutral. Take lifts of the local $w$ in all $G_q$. Their
product is a scalar multiple of $s$. The lift at $p$ preserves
$\CC\ve_X$ and the others commute with $U$. Thus $\ve_X$ is neutral
too, and the fixed-vector criterion applies.
\end{proof}

\subsection{Normalizing the local actions}
By Lemma~\ref{squareform} there is a label $X$ with $p\mid d_X$
for each $p$. Lemma~\ref{blocks} shows that $G_p$ fixes $\ve_X$,
so $G_p$ contains no nonidentity scalar. The projective action of
the $p$-factor thus lifts uniquely to $G_p$. Taking the product
of the commuting lifts gives a representation
\[
  \rho\colon\SL_2(\Z/N\Z)\longrightarrow\mathrm U(\CC^\Omega),
  \qquad \rho(u)=T,\qquad \rho(w)=\lambda s,\quad \lambda^4=1.
\]
For a set $J$ of prime divisors of $n$, write $N_J=\prod_{p\in J}N_p$.
Let $W_J,U_J,H_{a,J}$ be the images of $w,u,h_a$ in the factors of
$J$, taking the identity elsewhere. We use $p$ for $\{p\}$ and
$p'$ for its complement. In particular
\[
           W=W_p,\qquad W'=W_{p'},\qquad WW'=W'W=\lambda s .
\]
In the fixed-vector criterion we can replace $s$ by $W$, since
$W'$ commutes with $U$.

The Galois theorem for linear lifts of the modular representation
\cite[Theorem~II and Remark~4.5]{DLN} gives
$\lambda s\in\operatorname{Mat}_{\Omega}(\Q(\zeta_N))$ and
\[
    \rho(h_a)=\sigma_a(\lambda s)(\lambda s)^{-1}
             =\frac{\sigma_a(\lambda)}{\lambda}\,H_a,
      \qquad (H_a v)_X=v_{aX},
\]
where the second equality follows from \eqref{galois}.
If $a$ acts only at $p$, then $\rho(h_a)$ fixes $\ve_X$ for
$p\mid d_X$. As $H_a$ is a permutation, the scalar must be one.
The local units generate the full Galois group. Hence
$\lambda=\pm1$, $\rho(h_a)=H_a$, and conjugating $T$ gives
\begin{equation}\label{twist}
                      \theta_{aX}=\theta_X^{a^2}.
\end{equation}

For later use, $W_J$ is symmetric and unitary, has entries in
$\Q(\zeta_{N_J})$, and satisfies
\begin{equation}\label{localcov}
 W_J^2=H_{-1,J},\qquad
 \sigma_a(W_J)=H_{a,J}W_J=W_JH_{a,J}^{-1}.
\end{equation}
To see this, conjugation by $\operatorname{diag}(a,1)$ on the group
induces $\sigma_a$ on the representation, as is seen on $w,u$
from $\sigma_a(s)=H_a s$ and $\sigma_a(T)=T^a$.
Applying this to the local Weyl element proves the second identity
and the field assertion. Complex conjugation gives
$\overline{W_J}=W_J^{-1}$, which proves symmetry by unitarity.
Since $H_{a,J}$ fixes the unit, \eqref{localcov} implies that
$W_J\ve_0$ is rational and invariant under the inertia groups
at the primes in $J$.

\subsection{The first column of a local Weyl matrix}

To bound the denominators of $W_J$, we use a second rotation identity.
Put $A_m=sT^m s^{-1}$ and let $L_m^{ij}$ be the rotation trace
$\nu^{(i,j^*)}_{m,1}$, extended linearly to $K_0(\M)$ with scalars.
In \cite[Proposition~6.1]{NS} the dual in $(i,j^*)$ cancels the
dual on the second index. Thus, writing $N_{AB}^V=[A\otimes B:V]$,
\begin{align}
 L_m^{ij}([V])
   &=\sum_{A,B\in\Omega}s_{iA}s_{jB}
        (\theta_A/\theta_B)^m N_{AB}^V,\label{indicator}\\
 L_m^{ij}(e_X)
   &=(A_m)_{iX}\overline{(A_m)_{jX}}.\label{rotation-id}
\end{align}
Indeed, contract \eqref{indicator} with $\overline{\chi_X(V)}/f_X$.
Multiplicativity gives $(A_m)_{iX}(A_{-m})_{jX}$ since
$s_{XA}=\chi_X(A)/\sqrt{f_X}$. Now $A_m$ is unitary and symmetric
as $s^2$ commutes with $T$, so $A_{-m}=\overline{A_m}$.

For a prime $\ell\mid m$ and $y$ with algebraic integer coefficients,
at every place above $\ell$ we have
\begin{equation}\label{frob}
 L_m^{ij}(y)^\ell\equiv L_{m/\ell}^{ij}(y^\ell).
\end{equation}
For an object, raise rotation eigenvalues to the $\ell$th power
and group consecutive strands \cite[Proposition~2.8(ii)]{NS}.
The general case follows by additivity \cite[Corollary~5.5]{NS}
and Frobenius in the commutative residue algebra.

\begin{lemma}\label{away}
The entries of $W_J$ are integral at every prime $\ell\notin J$.
Consequently $\bigl(\prod_{q\in J}q\bigr)W_J$ has algebraic integer
entries.
\end{lemma}
\begin{proof}
Choose $m>0$ congruent to one modulo $N_J$ and zero on the
complementary factors. When testing at $\ell\notin J$ we can also
require $\ell\mid m$. The identity $u(wuw^{-1})u=w^{-1}$ gives
\[
             A_m=U_J^{-1}W_J^{-1}U_J^{-1}.
\]
Write $R=W_J^{-1}$. For each $i$ choose $j$ so that row $j$ of $R$
is the conjugate of row $i$, using \eqref{localcov}.
By \eqref{rotation-id}, $L_m^{ij}(f_Xe_X)$ equals $f_XR_{iX}^2$
up to a root of unity. It is an algebraic integer.

Normalize the $\ell$-adic valuations by $v_\ell(\ell)=1$. If $\ell\mid f_X$,
then \eqref{frob} and $(f_Xe_X)^\ell=f_X^{\ell-1}(f_Xe_X)$ give
$v_\ell(f_XR_{iX}^2)>0$. Since $v_\ell(f_X)=2$ in this case and
$\Q(\zeta_{N_J})$ is unramified at $\ell$, we get
$v_\ell(R_{iX})\ge0$. The same conclusion is immediate when
$\ell\nmid f_X$. This proves the first assertion since $W_J=\overline R$.
For $\ell\in J$ use $W_J=\lambda sW_{J^c}^{-1}$ and the integrality
of $\ell s$ at $\ell$. This proves the second assertion.
\end{proof}

Fix $p\mid n$ and set
\[
                     K=pW,\qquad k_X=K_{X0}.
\]
\begin{proposition}\label{column}
Every $X\in P_p$ has $p\nmid d_X$ and twist of $p$-power order.
Every $p$-primary part of a twist in $\M$ occurs as a twist in $P_p$.
All entries of $K$ on $P_p\times P_p$ are nonzero algebraic integers.
The $k_X$ vanish outside $P_p$. For $X\in P_p$ they are nonzero
integers satisfying
\begin{equation}\label{norm}
 k_X\equiv k_0d_X\pmod p,\qquad p\nmid k_0,\qquad
 \sum_{X\in P_p} k_X^2=p^2,\qquad |P_p|\le p^2 .
\end{equation}
Moreover, $W\dd$ is supported on labels neutral at $p$.
\end{proposition}
\begin{proof}
By Lemma~\ref{blocks}, a label of degree divisible by $p$ is in a
singleton block distinct from $P_p$. Lemma~\ref{away} gives the
integrality of $K$. Put $m=n/p$. Modulo a place above $p$ we have
$ps_{XY}\equiv d_Xd_Y/m$ for $X\in P_p$ and all $Y$ by
\eqref{principal}. Since $K=\lambda ps(W')^{-1}$ and $(W')^{-1}$
is integral at $p$, the rows of $K$ on $P_p$ are proportional to
$d_X$ after reduction. Symmetry gives
\begin{equation}\label{rankmod}
              K_{XY}\equiv k_0d_Xd_Y\qquad(X,Y\in P_p).
\end{equation}
The column $K\ve_0$ is supported on $P_p$ and cannot vanish
modulo $p$, since $W'K\ve_0=\lambda\dd/m$ and $W'$ is integral at
$p$. Thus $k_0$ is a unit at $p$ and no entry in \eqref{rankmod}
vanishes. Rationality of the first column and unitarity of $W$
give \eqref{norm}.

Since $W$ commutes with the prime-to-$p$ part of $T$, the nonzero
entries $W_{X0}$ force $\theta_X=\theta_{X,p}$ on $P_p$.
The vector $\lambda s\ve_0=W'W\ve_0$ has nonzero projection onto every
$U$-eigenspace and $W'$ preserves each eigenspace. As $W\ve_0$
is supported on $P_p$, the assertion about twist values follows.
Finally $W\dd=\lambda n W'W^2\ve_0=\lambda n W'\ve_0$ is fixed by $U$.
\end{proof}

\section{Degrees and twist orders}\label{degrees}

Fix $p\mid n$. Within $P_p$ the neutral labels are exactly those of
twist one by Proposition~\ref{column}. Put
\[
       I_p=\{X\in P_p:\theta_X=1\},\qquad A_p=P_p\setminus I_p.
\]
A label called active without reference to a block may lie anywhere
in $\Omega$.

\subsection{The largest degree in a block}
We now relate divisibility of degrees to the occurrence of pairs of
primes in twist orders. For $p\mid n$ define
\[
 \mathcal N_p=\{q\mid n:\ q\text{ prime},\ q\ne p,\
            pq\nmid\ord(\theta_Y)\ \text{for every }Y\in\Omega\},
 \qquad B_p=\prod_{q\in\mathcal N_p}q .
\]
Thus $q\in\mathcal N_p$ if and only if $p\in\mathcal N_q$.
In particular $B_p=n/p$ exactly when every twist of order divisible
by $p$ has $p$-power order. We abbreviate $I_p,A_p,B_p$ by $I,A,B$
at the chosen prime $p$.

\begin{lemma}\label{largest}
Every degree in $P_p$ divides $B$. Conversely, $B$ divides the
degree of every label active at $p$ in $\M$. In particular
$d_Y=B$ for all $Y\in A$.
\end{lemma}
\begin{proof}
Let $Z\in P_p$ and $q\mid d_Z$ be prime. Then $q\ne p$.
If a label $Y$ were active at both $p$ and $q$, Lemma~\ref{blocks}
at $q$ would give $S_{ZY}=0$. But activity at $p$ implies
$p\nmid d_Y$ by the same lemma, so $\chi_Z(Y)\equiv d_Y$ at $p$
precludes this. Thus $q\in\mathcal N_p$, proving $d_Z\mid B$
by square-freeness.

Conversely, for $q\in\mathcal N_p$ the subspace spanned by all
labels active at $p$ is $G_q$-invariant, since $G_q$ commutes with
$U_p$. On this subspace $U_q$ is the identity. Its conjugates
generate $G_q$, so $G_q$ acts trivially there. For $Y$ active
at $p$ we get $\lambda s\ve_Y=W_{q'}\ve_Y$, which is integral at $q$ by
Lemma~\ref{away}. Its entry at $0$ is $\lambda d_Y/n$, so $q\mid d_Y$.
\end{proof}

\begin{lemma}\label{proper}
There are at least three distinct degrees $d_Z$ with $Z\in I$ and
$1<d_Z<B$. In particular $n$ is odd.
\end{lemma}
\begin{proof}
By Proposition~\ref{column}, $A$ is nonempty. Thus $B>1$.
The degrees of any two nonunit labels in $P_p$ have a common prime
factor, since \eqref{principal} gives $S_{XY}\ne0$ on $P_p$ and
Lemma~\ref{strict} applies. On the other hand, the gcd of all
nonunit degrees in $P_p$ is one. Indeed, applying \eqref{hit} to
an active label expresses $-1$ as an algebraic integer combination
of those degrees. All of them divide $B$, so one needs at least
three distinct proper divisors of $B$ greater than one to achieve
this gcd. They occur in $I$ by Lemma~\ref{largest}. The unit and
an active label bring $|P_p|$ to at least five. Now $|P_p|\le p^2$
excludes $p=2$.
\end{proof}

\subsection{Local inversion and the order of the twist}
We use the Hermitian inner product linear in the second variable.
For any $r$ invertible modulo $N_p$ we have
\[
       w^{-1}u^r w=u^{-1/r}h_{1/r}w^{-1}u^{-1/r}
                         \quad\text{in }\SL_2(\Z/N_p\Z).
\]
Consequently, for $Ux=x$ and $Uy=y$,
\begin{equation}\label{bruhat}
       \langle Wx,U^r Wy\rangle
              =\langle x,H_{1/r,p}W^{-1}y\rangle .
\end{equation}
For a set $O$ of labels let $\one_O=\sum_{Z\in O}\ve_Z$.

\begin{lemma}\label{tame}
No nonunit label is self-dual. Local inversion $H_{-1,p}$ moves
every label of $A$. Moreover $N_p=p$.
\end{lemma}
\begin{proof}
The matrices $s$ and $W$ are symmetric and integral at two,
by oddness of $n$ and Lemma~\ref{away}. All degrees are odd.
Reducing at a place above two gives, for either matrix $D$,
\[
      (D^2)_{YY}=\sum_Z D_{YZ}^2
                 \equiv\left(\sum_Z D_{YZ}d_Z\right)^2 .
\]
Since $s\dd=n\ve_0$ and $s^2$ is duality, no nonunit is
self-dual. For $Y\in A$, apply the same calculation to $W$.
Since $W\dd$ is supported on neutral labels,
$(H_{-1,p})_{YY}=0$ by \eqref{localcov}.

Suppose $N_p=p^\alpha$ with $\alpha\ge2$. Proposition~\ref{column}
gives a label in $A$ of twist order $p^\alpha$. Its inertia
stabilizer consists of square roots of one modulo $p^\alpha$ by
\eqref{twist}. Only $1$ is possible, since $p$ is odd and local
inversion has no fixed point on $A$. Its orbit therefore has
$p^{\alpha-1}(p-1)$ elements. As $|P_p|\le p^2$, we get
$\alpha=2$. The stabilizer of any other active label maps to
$\{1,-1\}$ modulo $p$. An element mapping to $-1$ would have
$p$th power $-1$ modulo $p^2$, which is impossible by local
inversion. Thus any further active orbit has at least $p-1$
elements, leaving at most one neutral label. This contradicts
Lemma~\ref{proper}.

Thus $A$ is a single orbit of size $p(p-1)$. Inertia invariance
and \eqref{norm} give $k_Y=\epsilon\in\{1,-1\}$ on $A$ and
$\sum_{Z\in I} k_Z^2=p$. Choose a nonunit inertia orbit $O\subset I$
of size $t$, with common entry $k_Z=k$.
The entries of $K\one_O$ are rational by \eqref{localcov}, hence
integers, and constant on $A$, say equal to $\mu$.
Using \eqref{bruhat} at $r=1$ and subtracting the orthogonality
relation at $r=0$ gives
\[
  ptk=\langle K\ve_0,(U-\id)K\one_O\rangle
      =\epsilon\mu\sum_{Y\in A}(\theta_Y-1)
      =-\epsilon\mu p(p-1).
\]
Indeed the twists on $A$ are the powers of a primitive $p^2$th root
indexed by the squares of units modulo $p^2$, counted with
multiplicity. Each square modulo $p$ has all its $p$ lifts with
the same multiplicity, so the sum of these twists is zero.
Now $p-1\mid tk$, whereas $t|k|\le tk^2\le p-1$.
Thus $O$ exhausts the nonunit part of $I$, contrary to
Lemma~\ref{proper}.
\end{proof}

\section{A distinguished orbit of twist one}\label{selection}

We have proved that $N=n$. We continue to work at a fixed prime
$p\mid n$ and write $\zeta=\zeta_p$. Our aim is to identify the
neutral labels of degree $B$ using only the modular action. The
integer
\[
                         j=p-k_0
\]
will occur first as the multiplicity of each nontrivial eigenvalue
of $U$ on the principal block, then as the size of the desired orbit.

\subsection{The active part of the first column}
For $a\in\F_p$ let $P(a)$ be the orthogonal projection onto the
$\zeta^a$-eigenspace of $U$ on the whole space $\CC^\Omega$.

\begin{lemma}\label{masslemma}
For each $a\ne0$ one has
\begin{equation}\label{mass}
   \sum_{Y\in A:\,\theta_Y=\zeta^a} k_Y^2=j,\qquad
   \sum_{Y\in\Omega:\,\theta_{Y,p}=\zeta^a}d_Y^2/n^2=j/p^2 .
\end{equation}
There is a sign $\epsilon$ such that $k_Y=\epsilon$ for all
$Y\in A$. In particular $j$ is even, $2\le j\le p-1$, and
$|A|=(p-1)j$.
\end{lemma}
\begin{proof}
For $x=y=\ve_0$ the right side of \eqref{bruhat} is $k_0/p$ for
all $r\ne0$. Fourier inversion gives
$\|P(a)W\ve_0\|^2=j/p^2$ for $a\ne0$. Replacing $W$ by
$\lambda s=W'W$ leaves this norm unchanged, proving \eqref{mass}.
Thus $j>0$, and \eqref{norm} yields
\begin{equation}\label{neutralnorm}
        \sum_{Z\in I\setminus\{0\}} k_Z^2
        =p^2-(p-j)^2-(p-1)j=j(p+1-j)>0 .
\end{equation}
Hence $j\le p$. Local inversion pairs the terms in each active
eigenspace, with equal $k_Y$. It follows that
$|k_Y|\le\sqrt{p/2}<p/2$ on $A$. All these integers are congruent
to $k_0 B$ modulo $p$, so they have a common value $c$.

To determine $c$, put $m=n/(pB)$ and let $J$ be the set of primes
dividing $m$. On the entire active subspace, $W'$ agrees with $W_J$
by the triviality of the actions at $q\mid B$ in the proof of
Lemma~\ref{largest}. Project $W'K\ve_0=\lambda p\dd/n$ onto this
subspace and take the coordinate at $Y\in A$. Since $d_Y=B$,
\[
                       c\,(m W_J\one_A)_Y=\lambda .
\]
The factor multiplying $c$ is an algebraic integer by
Lemma~\ref{away}. Hence $c=\epsilon=\pm1$. Each nontrivial
eigenvalue now occurs $j$ times in the block, and the pairing by
inversion makes $j$ even.
\end{proof}

\subsection{A rank-one projection}
Restrict to the principal block and let $V$ be the space of
vectors supported on $I$ that are invariant under inertia. Thus
$V$ has the orbit sums $\one_O$ for a basis. Define the compression
$D_0=P(0)K|_V$. It maps $V$ to $V$ since $W$ intertwines the
inertia action with its inverse. Define a real vector $b\in V$ by
\begin{equation}\label{bdef}
       b_0=-\epsilon j,\qquad b_Z=\epsilon k_Z\quad(Z\in I,\ Z\ne0).
\end{equation}

\begin{proposition}\label{compression}
In label coordinates, for $x\in V$ we have
\begin{equation}\label{compressed}
         D_0=p\,\id-\frac{bb^{\mathsf t}}{j},\qquad
         (Kx)|_A=-\frac{b^{\mathsf t}x}{j}\one_A.
\end{equation}
In particular
\begin{equation}\label{moments}
        \sum_{Z\in I} b_Z^2=j(p+1),\qquad
        \sum_{Z\in I} b_Zd_Z=jB.
\end{equation}
\end{proposition}
\begin{proof}
The operator $D_0$ is self-adjoint, since $W^2=H_{-1,p}$ acts
trivially on $V$. Its matrix in the orbit-sum basis has integer
entries by \eqref{localcov} and Lemma~\ref{away}. Average
\eqref{bruhat} over $r\in\F_p$, using unitarity at $r=0$.
For $x,y\in V$ the terms with $r\ne0$ all equal
$\langle x,Wy\rangle$. As $P(0)=p^{-1}\sum_r U^r$, this gives
\[
                    D_0^2=p\,\id+(p-1)D_0 .
\]
It follows that $Q=(p\,\id-D_0)/(p+1)$ is an orthogonal projection.

In the orbit-sum basis, whose Gram matrix is $\operatorname{diag}(|O|)$,
$Q$ is defined over $\Z_{(p)}$.
Its reduction modulo $p$ has rank one by \eqref{rankmod}.
Indeed, each reduced column is proportional to the restricted
degree vector, and the unit entry of the unit column is nonzero.
An idempotent has the same rank before and after reduction here,
since its image and kernel split the free $\Z_{(p)}$-module into
free summands. Hence $Q$ has rank one. Now
\[
          D_0\ve_0=p\ve_0+\epsilon b,\qquad
          \|b\|^2=j^2+j(p+1-j)=j(p+1)
\]
by \eqref{neutralnorm}. Thus $Q$ projects onto the line spanned
by $b$, proving the formula for $D_0$.

If $b^{\mathsf t}x=0$ for $x\in V$, then $P(0)Wx=x$.
Unitarity implies $Wx=x$. The active part of $Kx$ therefore
depends only on $b^{\mathsf t}x$. Evaluating at $\ve_0$ gives
the second formula in \eqref{compressed}.

Finally let $\dd_P$ be the restriction of $\dd$ to $P_p$,
extended by zero elsewhere. The vector
$x=\dd_P-\epsilon B K\ve_0$ belongs to $V$, since its active
coordinates vanish. Its image under $W$ is neutral by
Proposition~\ref{column}, block invariance and $W^2\ve_0=\ve_0$.
The fixed-vector criterion gives $Wx=x$, so $b^{\mathsf t}x=0$.
As $b^{\mathsf t}K\ve_0=pb_0+\epsilon\|b\|^2=\epsilon j$,
this proves the second identity in \eqref{moments}.
\end{proof}

\subsection{Counting the neutral labels of maximal degree}
Let $O\subset I$ be an inertia orbit of size $t$. For $Z\in O$,
the vector
\[
              \one_O+\frac{\epsilon t b_Z}{j}\ve_0
\]
is orthogonal to $b$. It is fixed by $W$ by the preceding proof
and hence by $G_p$, since it is neutral. Applying the fixed-vector
criterion with $s$ gives, for every $Y\in\Omega$ active at $p$,
\begin{equation}\label{mean}
         \sum_{X\in O}\chi_Y(X)=-\frac{\epsilon t b_Z}{j}.
\end{equation}
The right side is a rational algebraic integer. For $Z\ne0$,
Lemma~\ref{strict} bounds the modulus of each summand strictly by
$d_Z$. We have therefore proved
\begin{equation}\label{strictmean}
         j\mid t b_Z,\qquad |b_Z|< j d_Z\quad(Z\ne0).
\end{equation}

\begin{proposition}\label{full}
The labels in $I$ of degree $B$ form a single inertia orbit $L$ of
size $j$. On $L$ one has $b_Z=1$. In particular $j\mid p-1$, and
\begin{equation}\label{sumrow}
     \sum_{X\in L}\epsilon\chi_Y(X)=-1
                 \qquad (Y\text{ active at }p).
\end{equation}
\end{proposition}
\begin{proof}
For $Z\in I$ put $\ell_Z=B/d_Z$. The congruence in \eqref{norm}
and $\epsilon\equiv k_0 B\pmod p$ give
\begin{equation}\label{residue}
                       b_Z\ell_Z\equiv1\pmod p ,
\end{equation}
including at $0$ since $k_0=p-j$.
For $Z\ne0$, duality pairs $Z$ with a distinct label of equal
$k$-value, since $W$ commutes with duality. By \eqref{neutralnorm},
\[
                 2 b_Z^2\le j(p+1-j)\le (p+1)^2/4.
\]
Thus $|b_Z|<p-1$ for every nonunit in $I$. When $\ell_Z=1$
we must have $b_Z=1$.

Let $F$ be the number of these labels. For all remaining $Z$,
including the unit, $\ell_Z>1$. Hence the integer $b_Z\ell_Z$ in
\eqref{residue} cannot equal one. It is at least $p+1$ or at most $1-p$.
Consequently
\[
     -\frac{b_Z^2}{p-1}\ \le\ \frac{b_Z}{\ell_Z}\
                    \le\ \frac{b_Z^2}{p+1}\qquad(\ell_Z>1).
\]
Sum these bounds and use \eqref{moments} to obtain
\begin{equation}\label{sandwich}
 F-\frac{j(p+1)-F}{p-1}\ \le\ j\
                 \le\ F+\frac{j(p+1)-F}{p+1}.
\end{equation}
Equality on either side forces $b_Z\ell_Z$ to be constant on all
labels with $\ell_Z>1$, equal to $1-p$ on the left or $1+p$ on
the right. Comparing with the unit then gives $|b_Z|=j d_Z$ on
all these labels. This contradicts \eqref{strictmean} for any of
the nonunits supplied by Lemma~\ref{proper}.

The strict inequalities in \eqref{sandwich} give $0<F<2j$.
Every orbit counted by $F$ has size divisible by $j$ by
\eqref{strictmean}, since $b_Z=1$. Hence there is exactly one,
of size $j$. Equation~\eqref{mean} gives \eqref{sumrow}.
\end{proof}

\section{Character fields and a second orbit}\label{periods}

Retain the orbit $L$ of Proposition~\ref{full} and put $t=|L|=j$.
We will use the variation along $L$ in two ways. On the active rows
it determines the character field of the labels in $L$. On the
neutral rows it detects a second orbit $L'$ of the same size.
The equality $t=j$ is essential in the first argument.

\subsection{Periods and the neutral projection}
Let $H$ be the stabilizer of a label in $L$ under $\F_p^\times$.
It has index $t$. Let $h=|H|=(p-1)/t$, and put
$\mathcal H=\F_p^\times/H$. Index $L$ by $X_i$,
$i\in\mathcal H$, so that $aX_i=X_{ai}$ for local inertia.
Put $\zeta=\zeta_p$ and define the periods and their matrix by
\[
       \eta_C=\sum_{a\in C}\zeta^a,\qquad
       E=(\eta_{Ci})_{C,i\in\mathcal H}.
\]
We write $\dagger$ for the adjoint. For the all-ones
column $\one$ of length $t$ we have
\begin{equation}\label{gram}
 E\one=-\one,\qquad EE^\dagger=p\,\id-h\one\one^{\mathsf t}.
\end{equation}
Indeed the $(C,D)$ entry of the product is
$\sum_{u\in DC^{-1}}\sum_{v\in\F_p^\times}\zeta^{v(1-u)}$.
Thus $E/\sqrt p$ is unitary on the subspace of vectors with
coordinate sum zero.
Write $R_L$ for the space of vectors supported on $L$ with
coordinate sum zero. For $x\in R_L$, the sum over $r\ne0$ of the
right side of \eqref{bruhat} with $y=x$ is zero, because the inertia
average of $x$ vanishes. Including $r=0$ gives
\begin{equation}\label{neutral}
   \|P(0)Wx\|^2=\|P(0)sx\|^2=\|x\|^2/p\qquad(x\in R_L),
\end{equation}
where the first equality uses $\lambda s=W'W$ and
commutation of $W'$ with $U$.

\subsection{The active rows}
As in Lemma~\ref{squareform}, $\mathsf M(|z|^2)$ denotes the
mean of $|\sigma(z)|^2$ over the Galois conjugates of $z$.

\begin{lemma}\label{variance}
For every active $Y$,
\begin{equation}\label{var}
 \sum_{i\in\mathcal H}\mathsf M\bigl(|\epsilon\chi_Y(X_i)+1/t|^2\bigr)
                     \ \ge\ p(1-1/t).
\end{equation}
Equality holds if and only if $\epsilon\chi_Y(X_i)=\eta_{Ci}$ for some
$C\in\mathcal H$ and every $i$.
\end{lemma}
\begin{proof}
By \eqref{galois}, $\epsilon\chi_Y(X_1)$ is fixed by $H$ and the values on
$L$ are its local conjugates. The nontrivial $p$th roots of unity
form an integral basis over $\Z[\zeta_{N/p}]$, since
$\Z[\zeta_N]=\Z[\zeta_{N/p}][\zeta_p]$ and the relative degree
is $p-1$. Grouping terms by $H$-cosets, we obtain
\[
   \epsilon\chi_Y(X_i)=\sum_C a_C\eta_{Ci},\qquad
   a_C\in\Z[\zeta_{N/p}],\qquad \sum_C a_C=1 .
\]
The last equality follows by summing over $i$ and using
\eqref{sumrow}. Subtracting the mean and applying \eqref{gram}
gives
\[
 \sum_i|\epsilon\chi_Y(X_i)+1/t|^2=p\left(\sum_C|a_C|^2-1/t\right).
\]
This equality also holds under conjugation. Averaging gives
\eqref{var}. Equality requires just one nonzero coefficient, which
must be one. The converse follows from the same calculation.
\end{proof}

\begin{proposition}\label{period-equality}
Equality holds in \eqref{var} for every active $Y$.
For $X\in L$, the character field
$\Q(\chi_X(Y):Y\in\Omega)$ is the degree-$t$ subfield of
$\Q(\zeta_p)$, and $h$ is odd.
\end{proposition}
\begin{proof}
Sum the squared norms of the active projections of $sx$ over
an orthonormal basis of $R_L$. By \eqref{neutral} the result is
$(1-1/p)(t-1)$. Computed row by row, this is the sum of
the squared norms after subtracting the mean on $L$.
The mean of $\epsilon\chi_Y$ there is $-1/t$ for active $Y$.
Averaging the resulting identity over Galois conjugates gives
\begin{align*}
 (1-1/p)(t-1)
 &=\sum_{Y\ {\rm active}}\frac{d_Y^2}{n^2}
           \sum_i\mathsf M\bigl(|\epsilon\chi_Y(X_i)+1/t|^2\bigr)\\
 &\ge \frac{(p-1)j}{p^2}\,p(1-1/t)
\end{align*}
by Lemmas~\ref{variance} and~\ref{masslemma}. Since $j=t$, the
lower bound equals the left-hand side. Thus every term of positive
weight attains equality.

Let $\sigma$ act trivially on $\zeta_p$, and denote its permutation
of the labels also by $\sigma$. For $X\in L$ and every active $Y$,
the period formula gives $s_{Y,\sigma X}=s_{Y,X}$.
Thus $\ve_{\sigma X}-\ve_X$ and its image under $s$ are both
supported on neutral labels. The difference is fixed by $G_p$.
If the two labels were distinct, inertia would fix each of them,
contrary to $t>1$. This proves the field assertion, since the
inertia orbit has size $t$. Duality now acts on $L$ by $-1\in
\F_p^\times$. It has no fixed point by Lemma~\ref{tame}, so
$-1\notin H$ and $h$ is odd.
\end{proof}

\subsection{The neutral rows}
We now work inside the principal block. The local matrix entries
lie in $\Q(\zeta_p)$ by \eqref{localcov}, so their period
coefficients are ordinary integers.

\begin{lemma}\label{vary}
There is exactly one inertia orbit $L'\subset I$ on which the rows
of $K$ are nonconstant on $L$. It is disjoint from $L$, has size
$t$, and its rows on $L$ are pairwise distinct.
For every $Z\in J:=I\setminus(\{0\}\cup L\cup L')$,
one has $t\mid b_Z$.
\end{lemma}
\begin{proof}
By Proposition~\ref{column} and \eqref{localcov}, each $K_{Y,X_i}$ is an algebraic integer in
$\Q(\zeta_p)$ whose expansion in periods has the form
\[
 K_{Y,X_i}=\sum_C c_{Y,C}\eta_{Ci},\qquad c_{Y,C}\in\Z .
\]
Define
\[
 Q_Y=t\sum_C c_{Y,C}^2-\left(\sum_C c_{Y,C}\right)^2
     =\sum_{\{C,D\}\subseteq\mathcal H,\ C\ne D}(c_{Y,C}-c_{Y,D})^2 ,
\]
where the last sum is over unordered pairs. By \eqref{gram},
the squared norm of row $Y$ of $W$ restricted to $R_L$ is
$Q_Y/(pt)$. On the other hand, \eqref{neutral} says that
$P(0)W$ on $R_L$ is an isometry multiplied by $1/\sqrt p$.
Taking the sum of squared norms on an orthonormal basis gives
\begin{equation}\label{qsum}
                       \sum_{Y\in I} Q_Y=t(t-1).
\end{equation}

Suppose the $m$ rows in $I$ that vary on $L$ form $c$ inertia orbits.
Each such row has $Q_Y\ge t-1$. Indeed, if $a$ coefficients attain
the minimum, then $Q_Y\ge a(t-a)\ge t-1$. Thus $m\le t$ by
\eqref{qsum}. By \eqref{localcov} the row sum over each orbit is
constant on $L$. These give $c$ independent relations on $R_L$.
The scaled isometry has rank $t-1$, so $t-1\le m-c$. Hence
$m=t$, $c=1$ and the sum is the only relation up to scale.
In particular the rows are distinct.

Equality $Q_Y=t-1$ forces one coefficient to differ by one from
all the others, which coincide. The row sum on $L$,
equal to $-\sum_C c_{Y,C}$, is therefore $\pm1$ modulo $t$.

Since $b_Z=1$ on $L$ and $t=j$, Proposition~\ref{compression}
gives the row sums
\[
             \sum_{X\in L}K_{Y,X}=p\,\one_{Y\in L}-b_Y
                                    \qquad(Y\in I).
\]
On $L$ the sum is $p-1$, divisible by $t$. Hence the varying
orbit $L'$ is disjoint from $L$. On $J$ each row is constant on
$L$, so its common entry $-b_Y/t$ is a rational algebraic integer.
This proves the divisibility.
\end{proof}

Every automorphism fixing $\zeta_p$ fixes $L$ pointwise by
Proposition~\ref{period-equality}. Its permutation commutes with
$W$ and preserves $I$. Each row from $L'$ is nonconstant on $L$
and unique among all rows from $I$, so $L'$ is fixed pointwise too.
Both inertia orbits have size $t$, so their stabilizers in the
cyclic group $\F_p^\times$ coincide with $H$.
Thus
\begin{equation}\label{fields}
 \Q(\chi_X(Y):Y\in\Omega)=\Q(\zeta_p)^H
                      \qquad(X\in L\cup L').
\end{equation}
Both orbits are closed under duality, which acts on them by local
inversion.
Since $L$ contains every neutral label in the block of degree $B$,
the common degree of $L'$ is a proper divisor of $B$.

For comparison across primes, extend all vectors supported on $I$
by zero to $\Omega$. Define $g$ on $I$ by
\begin{equation}\label{g}
     g_Z=-\epsilon b_Z/t,\qquad
     \bigl((\id-W)\ve_0\bigr)|_I=(t/p)g .
\end{equation}
The second identity follows from \eqref{bdef}. What matters for
the comparison is that $g_0=1$, that $g$ is constant on dual pairs,
and that $g_Z$ is an integer on $J$ by Lemma~\ref{vary}.

\section{Comparing different primes}\label{graph}

Write $\mathcal P$ for the set of prime divisors of $n$ and restore
the subscript $p$ on the local notation. Denote by $F_p$ the orbit $L$ of
degree $B_p$ and by $D_p$ the orbit $L'$ from Lemma~\ref{vary}.
Choose $X_p\in D_p$ and put $d_p=d_{X_p}$. Thus
\begin{equation}\label{dp}
              1<d_p<B_p,\qquad d_p\mid B_p,\qquad B_p\mid n/p .
\end{equation}
Define a directed graph on $\mathcal P$ by
\[
                   p\longrightarrow q\quad\Longleftrightarrow\quad q\mid d_p .
\]
It has no loops and each vertex has an outgoing arrow.
We first show that a divisibility at $p$ forces a character
congruence for $X_q$ at the same prime.

\begin{proposition}\label{arrows}
If $p\to q$, then $D_q\subset J_p$. In particular $p\nmid d_q$,
so no pair of vertices carries opposite arrows.
\end{proposition}
\begin{proof}
Since $q\mid B_p$, no label is active at both primes. As in the
proof of Lemma~\ref{largest}, $G_q$ acts trivially on the subspace
spanned by labels active at $p$. It also acts trivially on the
$G_p$-span $V$ of that subspace, since $G_p$ and $G_q$ commute.
On $V^\perp$ the operator $U_p$ is trivial. As $V^\perp$ is
$G_p$-invariant, all of $G_p$ acts trivially there.
It follows that $(\id-W_p)\ve_0$ lies in $V$ and
$(\id-W_q)\ve_0$ lies in $V^\perp$.

Outside the twist-one labels these two vectors have disjoint
supports, by Proposition~\ref{column}. Their twist-one parts are
$(t_p/p)g_p$ and $(t_q/q)g_q$, with the vectors in \eqref{g}
extended by zero. Thus
\begin{equation}\label{orthogonal}
                         g_p^{\mathsf t}g_q=0 .
\end{equation}
Both $D_p$ and $F_p$ have degrees divisible by $q$, and so are
disjoint from $P_q$. Likewise $p\mid B_q$, so $F_q$ is disjoint
from $P_p$. Since $P_p$ is Galois-stable, $D_q$ is either disjoint
from $P_p$ or contained in $J_p$.

In the first case the common support of $g_p$ and $g_q$ consists
of the unit and $J_p\cap J_q$. The unit contributes one to
\eqref{orthogonal}. On the intersection, both vectors have integer
entries constant on dual pairs by \eqref{g} and Lemma~\ref{vary}.
Each pair has two members by Lemma~\ref{tame}, so its contribution
is even. This contradicts \eqref{orthogonal}. Thus $D_q\subset J_p$,
and $p\nmid d_q$ follows from Proposition~\ref{column}.
\end{proof}

\subsection{An inequality for each pair}
For each vertex define
\[
                 m_p=p\prod_{r\to p}r,\qquad a_p=\frac{m_p}{d_p}.
\]
Every prime dividing $m_p$ gives a congruence for $\chi_{X_p}$,
since Proposition~\ref{arrows} gives $X_p\in P_r$ for each
$r\to p$, and $X_p\in P_p$ by construction.

\begin{lemma}\label{pair}
For any two distinct vertices $p,q$ we have $a_p a_q<4$.
Moreover, $p^2<n$ for every vertex $p$.
\end{lemma}
\begin{proof}
By symmetry and \eqref{fields},
$S_{X_pX_q}\in\Q(\zeta_p)\cap\Q(\zeta_q)=\Q$.
In particular both $\chi_{X_p}(X_q)$ and $\chi_{X_q}(X_p)$ are
rational algebraic integers. Put
\[
                       \Delta_{pq}=d_pd_q-S_{X_pX_q}.
\]
By Lemma~\ref{strict}, $0<\Delta_{pq}<2d_pd_q$.
For every prime $r\mid m_p$ the integer $d_q-\chi_{X_p}(X_q)$ is
divisible by $r$ by \eqref{principal}. As $m_p$ is square-free,
\[
      d_p m_p\mid\Delta_{pq},\qquad d_q m_q\mid\Delta_{pq}.
\]
Multiplying the corresponding inequalities gives
\[
             a_p a_q\le
            \left(\frac{\Delta_{pq}}{d_pd_q}\right)^2<4.
\]

For any $p$ choose an outgoing arrow $p\to q$.
The first divisibility gives $p\le m_p<2d_q$.
Neither $q$ nor $p$ divides $d_q$, by \eqref{dp} and
Proposition~\ref{arrows}. Thus $p<2n/(pq)<n/p$, as $q\ge3$.
\end{proof}

\subsection{Cancellation over the primes}

\begin{theorem}\label{exclude}
There is no simple non-pointed integral modular category of
cube-free dimension.
\end{theorem}
\begin{proof}
In the setting of Section~\ref{local}, the dimension is $n^2$ by
Lemma~\ref{squareform}, and $n$ is odd by Lemma~\ref{proper}.
Give each vertex the weight $w_p=\log p/\log n$. Square-freeness
gives $\sum_p w_p=1$, and Lemma~\ref{pair} gives $w_p<1/2$.
In the weighted sum of the logarithms of the $a_p$, each arrow
$p\to q$ contributes $-w_p\log q$ at its tail and $w_q\log p$ at
its head. These terms cancel. Hence
\[
             \sum_{p\mid n}w_p\log a_p
              =\sum_{p\mid n}w_p\log p\ \ge\ \log 3.
\]
On the other hand, let $\log a_u$ and $\log a_v$ be the two
largest values at distinct vertices, in decreasing order.
The weight on the largest is at most $1/2$, so
\[
              \sum_{p\mid n}w_p\log a_p
             \le \tfrac12(\log a_u+\log a_v)<\log 2
\]
by the pair inequality. This is a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Proposition~\ref{minimal} reduces the theorem to the exclusion
of a simple non-pointed integral modular category of cube-free
dimension. This is Theorem~\ref{exclude}.
\end{proof}

\section*{Acknowledgment}
Sebastian Burciu was supported by a grant of the Ministry of
Research, Innovation and Digitization, CNCS--UEFISCDI, project
number PN-IV-P1-PCE-2023-0264, within PNCDI~IV.
S\'ebastien Palcoux is supported by the National Natural Science
Foundation of China (NSFC), Grant no.~12471031.

\end{document}